\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[textwidth=157mm,textheight=238mm,top=29mm,
            headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{enumitem,booktabs,caption,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{titlesec}
\definecolor{ink}{HTML}{153F54}
\definecolor{sea}{HTML}{00695F}
\definecolor{rust}{HTML}{A33A27}
\definecolor{slate}{HTML}{485761}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
            pdfdisplaydoctitle=true,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Optimal Rules for Online Bin Packing with Dispatch Deadlines},
  pdfauthor={AI-generated research manuscript},
  pdfsubject={AI research candidate. Deterministic and parametric competitive analysis.},
  pdfkeywords={Online Bin Packing with Dispatch Deadlines, OBP-DD, parametric, bounded item sizes, First-Fit, Best-Fit, Earliest-Fit}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \fi
\ifdefined\pdftrailerid \pdftrailerid{} \fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15 \fi
\input{glyphtounicode}
\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{3pt}
\setlist{leftmargin=1.75em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\FF}{\mathrm{FF}}
\newcommand{\BF}{\mathrm{BF}}
\newcommand{\EF}{\mathrm{EF}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\cut}[1]{\par\newpage\markright{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Optimal Rules for Online Bin Packing\\[3pt]
with Dispatch Deadlines\par}
\vspace{10pt}
{\large AI-generated research manuscript\par}
\vspace{3pt}
{\small AI research candidate \enspace$\cdot$\enspace Version 2
 \enspace$\cdot$\enspace 14 December 2026\par}
\end{center}
\begin{abstract}
In Online Bin Packing with Dispatch Deadlines (OBP-DD), the optimal
deterministic competitive ratio is \(16/7\), even with voluntary openings
and early dispatch. We also obtain the exact parametric ratio for
bounded item sizes. With size cap \(0<\eta\le1\), it is \(2+r/(r^2+r+1)\) for
\(r=\max\{2,\lfloor1/\eta\rfloor\}\). First-Fit is optimal at every cap.
For Any-Fit rules with fixed pairwise comparisons of sizes and relative
opening order, we characterize optimality on unrestricted inputs by a
test on ordinary packings. If the minima in \(k\) bins sum to at most
one, their total load must be at least \(7(k-1)/9\). A rule with three priority classes based on
bin minima is optimal for any tie-breaking. Earliest-Fit has ratio \(7/3\).
We give a self-contained proof of the Best-Fit ratio \(27/10\), a value
that a contributor recalls Chiang et~al.\ announced at ISAAC 2026.
\end{abstract}

\section{Introduction}
A truck with space left can still be forced to leave by a single urgent
package. An offline planner might put several such packages on one truck
and keep the rest of the fleet available. For an online rule, the cost of
these early departures depends on how it distributes its smallest items.

Consider ordinary bin packing with capacity \(1000\) and arrival order
\(500,5,510,5,520,5\). First-Fit uses the oldest bin with enough room.
Best-Fit uses the fullest such bin. Both rules use three bins.
\begin{center}
\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Rule & First bin & Second bin & Third bin & Sum of minima\\
\midrule
First-Fit & \(500+5+5+5\) & \(510\) & \(520\) & \(1035\)\\
Best-Fit & \(500+5\) & \(510+5\) & \(520+5\) & \(15\)\\
\bottomrule
\end{tabular*}
\end{center}
If all items arrive together and the three items of size 5 are due
immediately, Best-Fit loses all three bins. First-Fit loses one. For
First-Fit, even the cheapest choice of one item from each bin exceeds
the capacity of an offline bin. We will show that the small difference
between \(1545/1000\) and \(14/9\) makes this example decisive.

\step{Prior bounds and announcement}
In ordinary online bin packing, both rules have ratio \(17/10\)
\cite{ff,bf,johnson}. Chiang, Hon, Iwama and Yang~\cite{chiy}
introduced OBP-DD. Their Theorems~2, 4 and 5 give \(16/7\) as the
Any-Fit lower bound and First-Fit ratio, and \(11/5\) as a general
deterministic lower bound. Section~6 of the conference paper asked
whether Best-Fit matches First-Fit and left its exact ratio undetermined.

A contributor recalls that Chiang et al.\ subsequently announced the tight
Best-Fit ratio \(27/10\) at the ISAAC 2026 Best Paper Award Presentation.
The program~\cite{program} identifies the talk but does not record this
value. Knowing the value, we derived a proof and checked it in Lean.
We claim neither priority for the value nor a difference from their proof.

\step{Our focus}
We close the deterministic gap and identify which placement rules
retain the optimum. A reserve of tiny items amplifies inefficient ordinary
packings and gives sharp lower bounds for every size cap
(Theorem~\ref{th:parametric}).

\cut{Model and results}
\section{Model and results}\label{sec:model}
An input \(I\) is a finite list of items in order of nondecreasing arrival
time. An item reveals its real arrival time \(a\), real deadline \(d\ge a\)
and real size \(s\in(0,1]\) on arrival. The rule knows the prefix through
this item, with no advance knowledge of the length. It must immediately
and irrevocably assign the item to a new unit bin or to an undeparted bin
with enough space. Each bin must leave by the earliest deadline of its
contents. At a tie, process all arrivals in list order before dispatches.
A departed bin cannot be used again. A \emph{point item} has \(a=d\).

Write \(A(I)\) for the number of bins used by rule \(A\), \(V\) for the
total volume, and \(\OPT(I)\) for the least offline cost. Offline, it is
equivalent to partition the occurrences into bins of load at most one
with a common time in the closed windows \([a,d]\) of each bin. A dispatch
provides this time. Conversely, assign each occurrence to its designated
bin on arrival and dispatch at the common time. In particular
\(V\le\OPT\).

An absolute factor \(r\) gives \(A(I)\le r\OPT(I)\) for every \(I\).
An asymptotic factor permits an additive constant uniform in \(I\).
We take the infimum of the admissible factors in each case. All rules
are deterministic. The lower bounds below witness failure of any smaller
factor on inputs of arbitrarily large optimum.

\step{Representing early departures}
Keep a permanent record of each bin, ordered by first use. An item may
enter an old record only if the new load is at most one and all earlier
items in the record have deadlines at least the current time. The rule
may always start a new record. An early-dispatch rule can simulate its
clock and departures internally, ignoring any record it considers
departed. Conversely, a prefix rule obeying these tests can dispatch
each physical bin at its earliest deadline. The tests forbid later
reuse. This preserves the assignment and the number of bins used.

\begin{theorem}[Deterministic optimum]\label{th:opt}
For every online rule \(A\), reals \(r<16/7\) and \(C\), and integer \(m\ge0\),
there is a finite input with \(\OPT\ge m\) and \(A>r\OPT+C\), even if the
rule can open bins voluntarily or dispatch early. First-Fit satisfies
\(7\FF\le7\OPT+9V\le16\OPT\). Hence both optimal factors are \(16/7\).
\end{theorem}

\step{Rules}
Except in lower bounds for arbitrary rules, we require Any-Fit. Reuse a feasible
bin whenever one exists, and dispatch each bin at its earliest deadline. Best-Fit breaks equal loads by opening order.
Earliest-Fit picks the feasible bin of smallest current deadline
\emph{before} insertion, breaking ties arbitrarily. Write \(\FF,\BF,\EF\) for the respective costs.

\step{A common observation}
A cut at \(t\) is taken after arrivals and before dispatches at \(t\).
Call bins present at the cut simultaneous. Two simultaneous Any-Fit bins
have loads summing to more than one. The first item of the newer bin
did not fit the older bin, and loads only increase.

In a fixed optimum, mark one earliest-deadline item per online bin and
group the bins by the offline bin containing their marked occurrences.
At its dispatch time \(t\), the entire group is simultaneous and all its
marks have arrived. Their sizes sum to at most one. Thus a bound
\(7(k-1)\le9S\) on each nonempty group of \(k\) bins with combined
load \(S\) at its cut proves \(7A\le7\OPT+9V\). The cuts may differ,
but each bin is counted once.

\begin{center}
\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Rule & Choice among feasible bins & Both ratios\\
\midrule
First-Fit & Oldest bin & \(16/7\)\\
Three classes (Theorem~\ref{th:classes}) & Lowest class of minimum size & \(16/7\)\\
Earliest-Fit (Theorem~\ref{th:ef}) & Earliest current deadline & \(7/3\)\\
Best-Fit (Theorem~\ref{th:bf}) & Greatest load, then oldest & \(27/10\)\\
\bottomrule
\end{tabular*}
\end{center}

\cut{The ordinary packing test}
\section{A test on ordinary bin packing}\label{sec:test}
Fix a comparison \(P(s,B,D)\). Here \(s\) is the arriving size and
\(B,D\) are the multisets of sizes in two feasible bins, with \(B\)
the newer bin. If \(P\) holds, prefer \(B\). Otherwise prefer \(D\).
Assume that an actual Any-Fit rule \(A\) realizes the comparison. At
each reuse its chosen bin must win against every other feasible bin.
The comparison is fixed for the whole run, with no access to deadlines,
absolute times, discarded bins or third alternatives. We require no
consistency on unreachable states. A comparison that admits no such
algorithm is outside the theorem.

First-Fit uses the constantly false comparison. For Best-Fit,
\(P(s,B,D)\) holds when the load of \(B\) strictly exceeds that of \(D\).
In ordinary bin packing use the same comparisons, starting empty with
no departures. All these ordinary runs can be realized by putting the
whole sequence at a single arrival time with common later deadline.

\begin{theorem}[Bin minima]\label{th:test}
For every such \(P\) and \(A\), the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(A\) admits asymptotic factor \(16/7\) in OBP-DD.
\item \(7A\le7\OPT+9V\) on every OBP-DD input.
\item On every finite ordinary run ending with \(k\) bins of loads \(L_i\)
and minimum item sizes \(m_i\),
\begin{equation}\label{eq:test}
  \sum_{i=1}^k m_i\le1
  \qquad\Longrightarrow\qquad
  9\sum_{i=1}^k L_i\ge7(k-1).
\end{equation}
\end{enumerate}
If \eqref{eq:test} fails, some fixed \(r>16/7\) fails even with any
additive constant and any prescribed lower bound on \(\OPT\).
\end{theorem}

Condition (iii) is a test on the rule, quantified over all finite
ordinary inputs. Choosing one item per bin with total size at most one
is possible precisely when the sum of the minima is at most one. We can
therefore work with specific marked occurrences, counting equal-sized
copies separately. The conclusion of the test charges one bin to the
dispatch and the rest to the volume of the entire group.

\step{Projection}
Fix any subset of the online bins present at a cut. Retain, in input
order, exactly the items in these bins through the cut. An ordinary run
on this subsequence reproduces their contents. Indeed, at every retained
arrival the selected bins that have already opened are still present.
If a new bin opened, none of these bins could have received the item.
If a retained bin won, all comparisons against retained alternatives
are unchanged. The winner is unique since two different winners would
have to beat each other. In particular, even if some pairwise comparisons
form a cycle, the original winner is retained at every relevant step. This proves the assertion by induction, also
for simultaneous arrivals.

Apply projection to each group of Section~\ref{sec:model}. Each minimum
is at most its mark. Hence (iii) implies (ii), which implies (i) by
volume. The argument will also allow us to transport a weighted estimate
for Best-Fit in Section~\ref{sec:bf}.

The opening example violates \eqref{eq:test} for Best-Fit with
\(k=3\) and total load \(S=1.545\), since \(15/1000\le1\) and
\(9S=13.905<14\). To turn this into a lower bound one must still
pack the unmarked items efficiently. For example, two of those items
are already larger than half a bin. The following construction accounts
for this obstruction.

\cut{Amplifying a violation}
\subsection{Turning one violation into a strict gap}\label{sec:amplify}
Suppose a run violates \eqref{eq:test}. Its volume \(S\) satisfies
\(9S<7(k-1)\). Mark one minimum item per bin, and let \(d\) be the
number of unmarked items. Present the list at one time, making the
marks due immediately and all other items due at a common late time.
With no previous bins present, each decision is reproduced by induction on arrivals, since
the same pairs of feasible bins are compared on the same arriving size. All \(k\)
bins then leave. The marks fit in one offline bin. Each unmarked item
is strictly smaller than one because it shared a bin with a mark.

\step{Auxiliary batches}
Choose an integer \(J>3(d+1)\). For a large integer \(h\ge13\) take
\(q=1/(3h)\) so small that each unmarked item fits in \(1-q\).
A round consists of \(J\) auxiliary batches followed by one copy of
the violating batch. Give all batches distinct increasing times.
Throughout this construction an urgent item is due at its arrival time,
and all long items have a common deadline after the final arrivals.

In units of \(q\), with capacity \(3h\), each auxiliary batch consists
of the following sequence. Give \(2h-1\) long items of size \(1\)
and one urgent item of size \(3\). Repeat twice the pair consisting of a long \(h+3\) followed by an
urgent \(h-1\). End with one more urgent \(h-1\).
Since \(2h+2+(h-1)>3h\), every Any-Fit rule produces loads
\[
                2h+2,\quad 2h+2,\quad 2h+2,\quad h-1 .
\]
All four bins leave. This adapts the four-bin pattern of
\cite[Theorem~2]{chiy}. The batch volume is \(V_q=7/3+5q\).

Offline, all urgent items of one auxiliary batch fill a bin. Pair the
two long \(h+3\) items and add \(h-7\) tiny items to reach \(1-q\)
in unit-capacity notation. The remaining \(h+6\) tiny items have
volume greater than \(1/3\). Thus each round supplies more than \(d+1\)
units of tiny stock.

\step{Completing the packing}
Fill the marked bin of each violating batch to within \(q\) of one
with earlier tiny items. Put each unmarked item in its own late bin
and fill to within \(q\) of \(1-q\), never exceeding the target.
After \(B\) rounds pack all remaining tiny items to capacity \(1-q\),
except possibly the last bin. If \(R\) is the number of late bins,
the early bins waste at most \(Bq\). Relative to \(1-q\), the late bins
waste at most \(Bdq+1\). Subtract the \(B(J+1)\) early capacities
from the total volume, allowing for both losses, to get
\[
 R(1-q)\le B\big(JV_q+S-J-1+(d+1)q\big)+1 .
\]
Give \(R\) point items of size \(q\) at distinct later times, one per
late bin offline. The online cost is \(B(4J+k)+R\) and
\(\OPT\le B(J+1)+R\). Consequently
\[
 \frac{7A-16\OPT}{B}
 \ge 12J+7k-16-\frac9{1-q}
 \left(JV_q+S-J-1+(d+1)q+\frac1B\right).
\]
The right side tends to \(7(k-1)-9S>0\) as \(q\to0\) and \(B\to\infty\).
Fix \(q\) small, then take \(B\) large.
For some \(c>0\), \(7A-16\OPT\ge cB\). There is an urgent point
window in each batch, and the bound on \(R\) is linear in \(B\).
Hence \(B\le\OPT\le DB\) for some constant \(D>0\). Thus
\(r=16/7+c/(14D)\) gives \(A-r\OPT\ge cB/14\), proving the theorem.

\cut{Arbitrary deterministic rules}
\section{A lower bound for arbitrary deterministic rules}\label{sec:lower}
A rule that knows the arriving deadline need not reproduce any ordinary
packing. It can also decline a feasible placement, potentially cutting a
four-bin batch short. We now prove the lower bound in
Theorem~\ref{th:opt} against such a rule. The key is to make the early
items fit in one offline bin in \emph{every} branch and keep enough
stock to pay for the shorter branches.

\subsection{Choosing deadlines without changing the past}
Fix a rule \(A\), reals \(r<16/7\) and \(C\), and a natural number \(m\).
Use the deadline bisection of Chiang et al.~\cite[Section~5, Algorithm~2
and Lemma~12]{chiy}. We give the timing explicitly since a rule can
use both elapsed time and the exact deadline values.

A phase starts with a gap \((l,u)\). All previous arrivals are at most
\(l\). Every online bin used so far contains an item due by \(l\), while
every item in offline stock has a window containing \([l,u]\).
Initially take \((0,1)\) and empty stock. Set
\[
     t=(l+u)/2,\qquad a_0=l,\qquad (i,j)=(t,u).
\]
For each size requested by the phase, bring item \(h\) at
\(a_h=(a_{h-1}+t)/2\) and reveal the deadline \(d=(i+j)/2\).
After observing the assignment, update
\[
 (i,j)\longleftarrow
 \begin{cases}
   (d,j) &\text{if the item is first in a new bin},\\
   (i,d) &\text{if it joins an old bin}.
 \end{cases}
\]
Call these \emph{first items} and \emph{reuse items}, respectively.
All arrivals are strictly before \(t\). Inductively \(t\le i<j\le u\),
first items are due by \(i\), and reuse items are due no earlier than
\(j\). No disclosed value changes.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[sea!10] (9.25,-.13) rectangle (10.75,1.8);
\draw[slate,-{Stealth[length=2mm]}] (0,0)--(13.2,0);
\foreach \x/\z in {0.25/l,6.25/t,9.25/i,10.75/j,12.25/u}{
 \draw[ink] (\x,-.10)--(\x,.11);
 \node[below] at (\x,-.10) {\(\z\)};
}
\foreach \x in {3.25,4.75}{\fill[ink] (\x,0) circle (1.9pt);}
\draw[slate,densely dashed] (6.25,.1)--(6.25,1.73);
\draw[rust,line width=1pt] (3.25,.59)--(9.25,.59);
\fill[rust] (9.25,.59) circle (2pt);
\node[anchor=east] at (3.08,.59) {First item};
\draw[sea,line width=1pt] (4.75,1.12)--(10.75,1.12);
\fill[sea] (10.75,1.12) circle (2pt);
\node[anchor=east] at (4.58,1.12) {Reuse item};
\draw[ink,line width=.75pt] (0.25,1.64)--(12.25,1.64);
\node[fill=white,inner sep=1.5pt] at (2.25,1.64) {Old stock};
\node[font=\footnotesize] at (10,.38) {Gap};
\end{tikzpicture}
\captionof{figure}{Two updates, first an opening and then a reuse.
The dots on the axis are arrivals. The two right endpoints become
\(i\) and \(j\), respectively. Every retained window covers the shaded gap.}
\label{fig:gap}
\end{center}

No old online bin survives until the first new arrival. Every bin
opened in the phase therefore has a first item and must leave before
the next arrival after \(i\). Offline we may dispatch the first items
at \(t\) with any old stock that fits. Retained items span \([i,j]\).
We continue with gap \((i,j)\). The stock is a description of the
unfinished offline partition. Its final destinations are fixed in
advance when realizing that partition.

In particular, the next gap is chosen only after the last observed
placement in the phase. No estimate on the number of future phases
is needed to schedule it. Every finite sequence of these updates leaves
positive space, which is where the real time model is used.

\cut{The four outcomes}
\subsection{Initial stock and the four possible outcomes}\label{sec:outcomes}
Choose integers \(M\ge m\) and \(N\ge\max\{M,13\}\), in this order, with
\[
 M\ge40+7\max\{C,0\},\qquad
 q=\frac1{3N},\qquad \rho=\frac{16}{7}-12q>r .
\]
In particular \(3Mq\le1\), \(q\le1/39\), and \(\rho>1\). Use only sizes
on the \(q\)-grid. In the initial phase present \(3NM\) tiny items of
size \(q\). Their volume is \(M\), and they all cover \(t\). Hence the
prefix has optimum \(M\). Let \(K\) be the number of online openings.
If \(K\ge3M\), stop immediately since \((3-r)M>C\).

Otherwise \(M\le K<3M\). All first items have combined size \(Kq\le1\).
Fill a single offline bin with them and \(3N-K\) reuse items. Dispatch
it at \(t\). The remaining reuse items give stock of volume \(M-1\).

\step{Starting a further phase}
Write \(F\) for the tiny volume in stock, \(n\) for the number of
medium items in stock and \(W\) for the total stock volume. Put
\(J=F-n/6\). Start a phase only when \(J\ge2\). This ensures at least
one unit of old tiny stock is available.

Present tiny items up to a volume of \(X=2/3+4q\), at most \(2N+4\)
items. Stop the phase as soon as the second bin opens, even on the last
tiny item. This is outcome E, with volume \(2q\le x\le X\).
Otherwise one bin holds all of \(X\).

Now use as much as needed of \(b,y,b,z,c\), where
\[
 b=\tfrac13-2q,\qquad y=\tfrac13+6q,\qquad
 z=\tfrac13,\qquad c=\tfrac13+3q .
\]
Since \(X+b=1+2q\), the first \(b\) opens a bin. If \(y\) opens one,
stop (Y). Otherwise \(X+y>1\) forces \(y\) to join \(b\), bringing this
bin to \(b+y=X\). The next \(b\) must open another bin. If \(z\) opens
one, stop (Z). Otherwise \(X+z>1\) forces \(z\) into the newest bin.
Finally \(c\) opens a bin because \(X+c>1\) and \(b+z+c=1+q\).
Stop (C). Voluntary dispatch can only remove reuse options.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lcccccc@{}}
\toprule
Outcome & Openings & First load \(D\) & Retained sizes & \(\Delta F\) & \(\Delta W\) & \(\Delta J\)\\
\midrule
E & 2 & \(2q\) & none & \(x-1\) & \(x-1\) & \(x-1\)\\
Y & 3 & \(2/3+5q\) & none & \(1/3+8q\) & \(1/3+8q\) & \(1/3+8q\)\\
Z & 4 & \(1-3q\) & \(y\) & \(2/3\) & \(1+6q\) & \(1/2\)\\
C & 4 & \(1\) & \(y,z\) & \(2/3+3q\) & \(4/3+9q\) & \(1/3+3q\)\\
\bottomrule
\end{tabular*}
\captionof{table}{Every outcome uses one early offline bin. The medium
items listed are the only new medium items retained for later use.}
\label{tab:outcomes}
\end{center}

\step{Updating the stock}
The first items have total size \(D\) as shown. For Y, Z and C these
totals are \(q+b+y,\ q+2b+z,\ q+2b+c\), respectively.
Use \((1-D)/q\) old tiny items to fill their bin and dispatch it at
\(t\). Retain all reuse items. Thus \(\Delta F\) equals the new tiny
inflow, \(x-2q\) in E and \(X-q\) otherwise, minus \(1-D\).
For example, in Z we spend \(3q\) and receive
\(X-q\) in tiny volume. The net gain is \(2/3\). Retaining \(y\) as well
raises \(W\) by \(1+6q\) and yields \(\Delta J=2/3-1/6=1/2\).
Only E can decrease \(J\), by less than one.

\cut{Stopping and completion}
\subsection{Why the construction stops in time}\label{sec:pot}
Let \(a\) count online bins so far and \(B\) early offline bins.
Charge the stock according to how many late bins it will need. To allow
one point item per late bin, use target capacity \(1-q\). The inequality
\(\rho-1\le(9/7)(1-q)\) suggests the potentials
\begin{equation}\label{eq:pots}
 \Phi=a-\rho B-\tfrac97 W,\qquad \Psi=\Phi+\tfrac37 J.
\end{equation}
The first potential measures the cost difference after allowing for
stock, up to rounding. The second controls how far the stock can fall
before we have earned the required difference.

\step{Progress}
Since \(\Delta B=1\), substituting Table~\ref{tab:outcomes} into
\eqref{eq:pots} gives the following lower bounds, with equality in the
last three columns.
\[
\begin{array}{c|cccc}
 &\mathrm E&\mathrm Y&\mathrm Z&\mathrm C\\ \hline
\rule{0pt}{2.6ex} 7\Delta\Phi\text{ at least}&1+48q&2+12q&3+30q&3q
\end{array}
\]
Here E uses \(x\le X\). In C the leading terms cancel because
\(4-16/7-(9/7)(4/3)=0\). Thus every phase gains at least \(3q/7\).
In Y, Z and C we also have \(\Delta J>0\), so \(\Psi\) increases.
In E,
\[
  \Delta\Psi=2-\rho+\tfrac67(1-x)
  \ \ge\ 2-\rho+\tfrac67(\tfrac13-4q)=\tfrac{60}{7}q .
\]
After initialization, \(a=K\ge M,\ B=1,\ J=W=M-1\). Hence
\[
 \Psi_0\ge M-\rho-\tfrac67(M-1)\ge(M-10)/7\ge C+3 .
\]
While \(\Phi<C+2\), the inequality \(3J/7=\Psi-\Phi>1\) makes another
phase legal. For fixed \(q>0\) the progress bound forces a finite stop
with \(\Phi\ge C+2\). At that point \(J\ge1\) because a single phase
decreases \(J\) by less than one.

\step{Late bins}
We have \(F\ge n/6+1\). Pair the medium items arbitrarily.
Each pair fits in capacity \(1-q\) since \(2(1/3+6q)\le1-q\).
Each pair requires at most \(1/3\) of tiny volume to reach this capacity. A possible singleton takes at most \(2/3\). Together they
require at most \(n/6+1/2\). Exact filling is possible on the grid.
Pack the rest of the tiny stock to this capacity except for a possible
partial bin. This yields \(R=\lceil W/(1-q)\rceil\) bins.

Give one point item of size \(q\) at each of \(R\) distinct increasing
times inside the last gap. Each costs a fresh online bin. Each late
offline bin receives one, since all retained windows cover these times.
Using \(R(1-q)<W+1-q\) and \(\OPT\le B+R\), we obtain
\[
 a+R-\rho(B+R)
 =\Phi+\tfrac97 W-(\rho-1)R
 \ge\Phi-\tfrac97(1-q)>C .
\]
The initial volume gives \(\OPT\ge M\ge m\). Since \(r<\rho\) and
\(\rho>0\), the claimed inequality follows. All the choices above construct one fixed finite input
for the specified rule. On replay, every prefix reveals the same
sizes, times and deadlines, so determinism gives the same placement
and the same intervening actions. No decision uses an announcement
that a prefix will be the last one. This proves the lower half of Theorem~\ref{th:opt}.

\cut{Small-item priorities}
\section{What First-Fit preserves}\label{sec:ff}

Theorem~\ref{th:test} reduces optimality for fixed comparisons to a
load estimate in ordinary packing. For First-Fit, opening order gives
the estimate directly. We then weaken the ordering requirement enough
to let the rule use deadlines and other information for many choices.

\subsection{The First-Fit bound}
We include a proof of the known ratio~\cite[Theorem~4]{chiy}.
Consider any group of Section~\ref{sec:model}, and write its bins in
opening order as \(B_0,\ldots,B_k\). Use \(L_i\) for the load of \(B_i\)
through the common cut, \(w_i\) for the size of its mark and
\(S=\sum_i L_i\). Every item of size \(s\) in \(B_j\) through the cut
was refused by every \(B_i\) with \(i<j\), since the older bin was
open when that item arrived. In particular
\begin{equation}\label{eq:refuse}
                     L_i+w_j>1\qquad(i<j).
\end{equation}

Here a group has \(k+1\) bins, so we need \(9S\ge7k\). This is immediate for \(k=0\) and follows from
\eqref{eq:refuse} for \(k=1\). Suppose \(k=2\) and \(S\le5/3\).
Every pair of loads sums to more than one, so each load is less than
\(2/3\). Every item in \(B_1\) at the cut has size above \(1/3\),
having been refused by \(B_0\). Thus \(B_1\) contains only its mark
at this cut. Equation~\eqref{eq:refuse} gives \(w_1+w_2>1\), although
both marks belong to one offline bin. Hence \(9S>15>14\).

For any \(k\ge1\), write \(w=w_k\). Sum rejections of successive marks by
their immediate predecessors, and then sum rejections of the newest
mark by all older bins. In symbols,
\[
   k<\sum_{i=0}^{k-1} L_i+\sum_{j=1}^{k}w_j,\qquad
   k<\sum_{i=0}^{k-1} L_i+kw .
\]
The first sum of loads is \(S-L_k\), and likewise in the second
inequality. Since \(L_k\ge w\) and \(\sum_i w_i\le1\), we have
\[
              k\le S-w+1,\qquad k\le S-w+kw .
\]
Multiply the first by \(k-1\) and add the second. This recovers
\(kS\ge k+(k-1)^2\) from the proof of \cite[Claim~11]{chiy}. For \(k\ge3\),
\[
       9\bigl(k+(k-1)^2\bigr)-7k^2=(k-3)(2k-3)\ge0.
\]
Summing over the groups gives \(7\FF\le7\OPT+9V\), completing
Theorem~\ref{th:opt}. Equality in the last arithmetic comparison at
\(k=3\) explains the four-bin batches in Sections~\ref{sec:test} and~\ref{sec:lower}.

\subsection{How much opening order is needed?}\label{sec:micro}
Fix \(0\le\theta\le1\). Require an Any-Fit rule to choose the oldest
feasible bin on items of size at most \(\theta\). Allow arbitrary
feasible reuse for larger items.
\begin{theorem}[Small items]\label{th:micro}
The class has a uniform absolute guarantee of \(16/7\)
exactly for \(\theta\ge1/3\). Below this threshold there is a single
rule in the class whose asymptotic ratio strictly exceeds \(16/7\).
\end{theorem}

For \(u>0\), call a bin \emph{exposed at \(u\)} if it contains an item
of size at most \(u\) and still has room for \(u\). At any cut and any
\(u\le\theta\), at most one bin is exposed at \(u\). If two were, consider the arrival
of an item of size at most \(u\) in the newer one. The older bin had
at least its current space then and was still available. Thus some
older feasible bin would have been chosen instead.

\cut{The sharp size threshold}
\begin{lemma}\label{lem:exposed}
If at most one bin is exposed at each of \(2/9,5/18,1/3\) at every
cut, an Any-Fit rule satisfies \(7A\le7\OPT+9V\).
\end{lemma}
\begin{proof}
Consider a group at its cut. We seek \(S\ge7(k-1)/9\) for \(k\) bins
of total load \(S\). Remove any bin with load at least \(7/9\), as it
pays for itself. Use \(k,S\) for the remaining count and load.
Every remaining bin has more than \(2/9\) space. At most one has a
mark of size at most \(2/9\), so \(k\le5\) by the sum of the marks.

For \(k\le2\) use nonnegativity and the pairwise load bound. For
\(k=3,4\), any bin of load at most \(2/3\) with at least two items is
exposed at \(1/3\). There is also at most one singleton, as two such
marks could not fit together. Thus at least \(k-2\) loads exceed
\(2/3\). The remaining two sum to more than one, so
\[
 S>1+\tfrac23(k-2)=
 \begin{cases}5/3&\text{if } k=3,\\7/3&\text{if } k=4.\end{cases}
\]

For \(k=5\), at least four marks exceed \(2/9\). If two exceeded \(5/18\), there would
still be two others exceeding \(2/9\), giving a sum greater than
\(2(5/18)+2(2/9)=1\). Among bins with marks
of size at most \(5/18\), at most one has load at most \(13/18\).
Thus \(S>1+3(13/18)=19/6>28/9\). Restore the removed bins and sum
over the groups.
\end{proof}

\step{Sharpness in Theorem~\ref{th:micro}}
The lemma proves sufficiency. For \(\theta<1/3\), consider the rule
that uses First-Fit through size \(\theta\) and the newest feasible
bin above it. Fix \(N\ge8\) so large that \((N-5)/(3N)>\theta\).
In units of \(1/(3N)\), let \(a=N-5,\ b=N+3\). For any positive integer
\(K\), give \(S=K(3N-1)\) separate batches. Each batch arrives at a
single time. Underlined sizes are urgent and the rest are long, as in
Section~\ref{sec:amplify}.
\[
 \underbrace{1,\ldots,1}_{2N-9},\
 \underline{7},\ b,\ \underline a,\ b,\ \underline a,\ \underline b .
\]
The first \(2N-9\) items and the urgent 7 together give the first bin load \(X=2N-2\). Each \(b\) opens a bin because
\(X+b=3N+1\). Each \(a\) joins the newest bin, giving \(b+a=X\).
The resulting loads are
\[
           X,\qquad X,\qquad X,\qquad b .
\]
In particular, each \(a\) could also have joined the first bin.
The rule bypasses it twice, preserving the same space in three bins.
All four depart. Offline the urgent items fill one bin since
\(7+2a+b=3N\).

After the batches give \(R=K(4N-3)\) point items of size one at distinct
later times. Each needs a new online bin. Offline, each pair of long
\(b\)'s takes \(N-7\) unit items and one point item, filling a bin.
The \(S(N-2)\) remaining units pack \(3N-1\) at a time with the remaining
\(K(N-2)\) point items. All bins are full, so
\[
  \frac{A}{\OPT}=\frac{4S+R}{S+R}
       =\frac{16N-7}{7N-4}
       =\frac{16}{7}+\frac{15}{7(7N-4)}.
\]
Holding \(N\) fixed and increasing \(K\) proves the asymptotic claim.
The necessity concerns a guarantee for the whole class.

The cutoff is effective even though the decisions above it need not
be consistent under deletion of bins. The proof of the guarantee
uses only the three exposure conditions, so those remaining decisions
can take account of clocks, deadlines and the full history.

\cut{Minimum-size priorities}
\subsection{Three priority classes suffice}\label{sec:classes}
First-Fit enforces a restriction on small items by ordering bins in
time. We can enforce a related restriction by looking at what is already
in a bin. Classify each bin by its current minimum item, give smaller
classes priority, and pick any feasible bin in the first feasible class.
We ask for a guarantee uniform over all deterministic tie-breaking
rules.

\begin{theorem}[Minimum-size priorities]\label{th:classes}
The three classes
\[
    (0,2/9],\qquad (2/9,1/3],\qquad (1/3,1]
\]
give \(7A\le7\OPT+9V\). For every single cutoff \(p\) defining two
classes, some tie-breaking rule fails to attain \(16/7\) even
asymptotically.
\end{theorem}

Write \(p_0=2/9,\ v=5/18,\ u=1/3\). For either \(s=p_0\) or \(s=u\),
consider two simultaneous bins that both contain an item of size at
most \(s\). Order the bins by the first receipt of such an item. The
second bin's first such item was too large for the first bin. Indeed,
before insertion the second bin was either unopened or of strictly
lower priority. The first bin was still available. This proves the
exposure bound at both \(p_0\) and \(u\). It also identifies an actual
item that was refused.

Only the five-bin case in Lemma~\ref{lem:exposed} needs a new argument.
Again remove loads at least \(7/9\). At most one of the five bins
contains any item of size at most \(p_0\). At least four marks
exceed \(p_0\), so all marks are smaller than \(u\) and at most one
exceeds \(v\). At most one bin has load at most \(2/3\), since each contains a mark below \(u\).

\step{Recovering the middle threshold}
At most one bin can meet all three conditions
\[
 2/3<L\le13/18,\qquad
 \text{all items exceed }p_0,\qquad \text{the mark is at most }v .
\]
In such a bin every item of size at most \(u\) has size at most \(v\).
Otherwise that item and the mark are distinct and sum to at most
\(u+v<2/3\). There must be a third item, making the load greater
than \(v+2p_0=13/18\). If two bins met all three conditions, the later
first receipt at threshold \(u\) would have size at most \(v\) and
would have fit in the other bin, a contradiction.

\step{Adding the loads}
If all loads are at least \(4/9\), their sum is at least
\(4/9+4(2/3)=28/9\). Otherwise take a bin of load \(m<4/9\).
If it has no item at most \(p_0\) and its mark is at most \(v\), it
is a singleton, so all other loads exceed \(1-v=13/18\). Pair it with
one other bin and use \(1+3(13/18)>28/9\).

In the remaining case it uses up at least one of the two exceptions,
an item at most \(p_0\) or a mark above \(v\). Of the other four bins,
all exceed \(2/3\), at most one uses the other exception, and at most
one meets the three displayed conditions. Hence two exceed \(13/18\).
The total is greater than \(1+2/3+2(13/18)=28/9\). This proves the
upper bound. Appendix~\ref{app:binary} proves sharpness in the
number of classes.

\step{Freedom within a class}
For instance, give \(0.45,0.60,0.05,0.10\) at time zero with respective
deadlines \(10,5,10,10\). Both bins are in the last class when the
third item arrives. Breaking ties by earliest deadline puts it in
the second bin, which now also receives the fourth item. First-Fit
puts both small items in the first bin. Thus an optimal rule can
make genuinely different choices without consulting bin age.

\cut{Earliest-Fit}
\section{Giving priority to deadlines}\label{sec:ef}
Earliest-Fit uses information excluded by Theorem~\ref{th:test}. A new
bin can acquire priority over all older bins in one step.
\begin{theorem}[Earliest-Fit]\label{th:ef}
For any tie-breaking, \(3\EF\le3\OPT+4V\). Both ratios are \(7/3\).
\end{theorem}

\step{Lower bound}
Fix \(n\ge2\), \(\eps=1/(6n+1)\), \(H=5n+3\). Give \(2n\) batches at
times \(t=2,4,\ldots,4n\). At each time give the following items in
column order.
\begin{center}
\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lccccc@{}}
\toprule
Size & \(x=1/2-\eps/2\) & \(2\eps\) & \(b=1/2-\eps\) & \(3\eps\) & \(b\)\\
Deadline & \(H\) & \(t+1\) & \(t\) & \(H\) & \(t\)\\
EF bin & 1 & 1 & 2 & 2 & 3\\
\bottomrule
\end{tabular*}
\end{center}
The first load reaches \(1/2+3\eps/2\), forcing the third item to open
a bin. The fourth item fits both bins. In particular \(x+5\eps\le1\) since
\(\eps\le1/13\). The second bin is due earlier, so it gets that item
and reaches \(1/2+2\eps\). Neither bin can now take the
last \(b\). First-Fit would have sent the fourth item to the first bin,
letting the two \(b\)'s share the second.

All bins leave before the next batch. Give \(n+1\) point items of size
\(\eps\) at consecutive integer times starting at \(4n+2\). Offline, the
second, third and fifth items of each batch fill one bin at \(t\).
Pair the \(x\)'s with one point item per pair. All fourth items and the
last point item fill one bin. Indeed,
\[
            2b+2\eps=2x+\eps=6n\eps+\eps=1 .
\]
By volume \(\OPT=3n+1\), versus
\(\EF=7n+1\).

\step{Upper bound}
Let \(T\) be the distinct offline dispatch times. Assign each EF bin
to the last \(t\in T\) no later than its earliest deadline. Such a
\(t\) exists by the offline placement of a minimum-deadline item.
For this group let \(t^+\) be the next time in \(T\), or \(+\infty\).
Mark the first item in each bin that takes its deadline strictly below
\(t^+\), allowing the opening item. Each mark is sent offline at a time
\(\tau\le t\). All group bins are present at \(t\).

Let \(L_B\) be final load and \(D_B=(3-4L_B)_+\). For each offline
time \(v\) let \(h(v)\) be the minimum of \(1/2\) and the final loads
of EF bins present at \(v\). Each offline bin at \(v\) provides
\(3-4h(v)\) for the group at \(v\), plus \(4h(v)s\) for each of its
items of size \(s\). This costs at most three per offline bin.

Within a group process bins in order of marking. Keep the first.
Let \(C\) be the next bin and \(B\) the bin retained so far.
When the mark of \(C\) arrived, \(B\) was already open and due before
\(t^+\). Either the mark opened \(C\) or, just before insertion, \(C\)
was due no earlier than \(t^+\). In either case the mark could not fit
in \(B\). Its size \(s\) satisfies \(s>1-L_B\). At the mark's offline
time \(\tau\le t\), both bins are present. Put \(z=\min(1-L_B,1-L_C)\). The pairwise load bound
gives \(z<1/2\), and each of \(L_B,L_C\) exceeds \(z\). Every third bin
present at \(\tau\) has final load above \(1-L_B\ge z\). Thus
\(h(\tau)\ge z\). Hence the new mark pays
\[
        4h(\tau)s\ge4z^2\ge(4z-1)_+=\min(D_B,D_C).
\]
Retain the bin with larger deficit. Its last surviving deficit is at
most \(3-4h(t)\). A mark can use its own allowance at an earlier
offline time, but never uses it twice. Each group uses just one group
allowance at its own time. Hence \(3\EF\le4V+\sum_B D_B\le4V+3\OPT\).

\cut{Best-Fit}
\section{The price of preferring fuller bins}\label{sec:bf}
A contributor recalls that Chiang et al.\ announced \(27/10\) at ISAAC 2026.
Knowing that value, we derived the proof below and verified it in Lean.
The tie convention below applies only to our analysis. We claim neither priority
nor a difference from their proof.

\begin{theorem}[Best-Fit]\label{th:bf}
Best-Fit, with equal loads resolved in opening order, has absolute and
asymptotic competitive ratio \(27/10\).
\end{theorem}

\step{Weights}
Use the capped version of the classical weighting function
\cite{bf,johnson}, in units of one tenth. Put
\[
   b(s)=\min\{1,\max\{0,6s-1\}\},\qquad
   w(s)=
   \begin{cases}
     12s+b(s) & 0<s\le1/2,\\
     10 & 1/2<s\le1 .
   \end{cases}
\]
Thus the bonus starts at \(1/6\) and reaches one at \(1/3\).
Write \(W(B)\) for the sum of weights in a bin. An offline bin has
weight at most 17. Without an item above \(1/2\), use \(w(s)\le15s\).
Otherwise the remaining volume is below \(1/2\). At most two remaining
items have positive bonuses. If two do, their combined bonus is at most
six times their total size minus two, hence at most one. The weight
is at most \(10+6+1=17\).

\step{Deficient bins}
For a nonempty set of items of load \(L\), all of size at least \(m\),
we claim
\begin{equation}\label{eq:heavy}
                L+m>1\quad\Longrightarrow\quad W\ge10 .
\end{equation}
An item above \(1/2\) suffices. Otherwise there must be at least two
items. The strict inequality matters for a single item of size \(1/2\). For \(m\le1/3\), use \(W\ge12L+2(6m-1)>10\). For \(m>1/3\)
each weight exceeds five.

Consider an ordinary Best-Fit run. A bin is deficient if \(W<10\).
If \(B\) is deficient and \(D\) older, then every item in \(B\)
was refused by \(D\). Indeed this holds at opening. If it holds at
a prefix and \(B\) is still deficient, let \(m_B\) be its minimum.
Then \(L_B+m_B\le1<L_D+m_B\). Thus \(D\) is strictly fuller and
the next item sent to \(B\) cannot fit in \(D\). Any increase of the older
load preserves the rejections. Since all weights are nonnegative,
deficiency at the end implies deficiency at every preceding step.

\step{Disjoint intervals}
Associate to each deficient bin the interval
\[
        \big(w(m_B),\, w(m_B)+10-W(B)\big]\subseteq[0,10].
\]
For two deficient bins \(D,B\) in this order, \(L_D+m_B>1\) and
\(L_D+m_D\le1\). Replace one \(m_D\) in \(D\) by \(m_B\) for the weight
calculation. Every size remains at least \(m_D\). The new load plus
\(m_D\) exceeds one, so \eqref{eq:heavy} gives
\(w(m_D)+10-W(D)\le w(m_B)\). This is precisely the inequality
placing the older interval entirely to the left of the newer one.
The use of a half-open interval handles equality.

The lengths are the deficits, so their sum is at most ten.
Thus \(k\) ordinary Best-Fit bins have total weight at least
\(10k-10\). Project each marked group at its cut as in
Section~\ref{sec:test}, applying this inequality separately to each
ordinary run. As each item is counted at most once, we obtain
\[
          10\BF\le 10\OPT+\sum_{x\in I}w(s_x)
                 \le 10\OPT+17\OPT .
\] Appendix~\ref{app:bf} proves the matching
lower bound.

\cut{Bounded item sizes}
\section{Parametric analysis of First-Fit}\label{sec:parametric}
Fix \(0<\eta\le1\). The algorithm may know that every item has size
at most \(\eta\). In Theorem~\ref{th:micro}, the threshold governs
the rule's choice on small items and larger items may still arrive.
Here the promise restricts the entire input.

\begin{theorem}[Bounded item sizes]\label{th:parametric}
Put \(r=\max\{2,\lfloor1/\eta\rfloor\}\) and
\(R_\eta=2+r/(r^2+r+1)\). Then
\[
        \FF\le\OPT+(R_\eta-1)V\le R_\eta\OPT .
\]
For every deterministic rule \(A\), reals \(p<R_\eta\) and \(C\), and
integer \(m_0\ge0\), there is a finite input respecting the cap with
\(\OPT\ge m_0\) and \(A>p\,\OPT+C\), even with voluntary openings and
early dispatch. Thus \(R_\eta\) is optimal both absolutely and asymptotically.
\end{theorem}

\begin{center}
\begin{tikzpicture}[x=1.09cm,y=1.22cm,font=\small]
\draw[slate,line width=.4pt,-{Stealth[length=2mm]}] (-.25,0)--(12.65,0)
 node[right,ink] {\(\eta\)};
\foreach \x/\lab/\height in {0/7/.47,1.1111/6/.82,2.6667/5/1.29,5/4/1.93,8.8889/3/2.81}{
 \draw[slate!60,densely dashed] (\x,0)--(\x,\height);
 \draw[slate] (\x,.06)--(\x,-.06) node[below,ink] {\(1/\lab\)};
}
\draw[slate!60,densely dashed] (12,0)--(12,2.81);
\draw[slate] (12,.06)--(12,-.06) node[below,ink] {\(2/5\)};
\foreach \a/\b/\h/\upn/\dnn in {0/1.1111/.4726/92/43,1.1111/2.6667/.8206/67/31,2.6667/5/1.2876/46/21,5/8.8889/1.9323/29/13,8.8889/12/2.8114/16/7}{
 \draw[sea,line width=1.1pt] (\a,\h)--(\b,\h) node[midway,above=2pt,ink]{\(\upn/\dnn\)};
 \draw[sea,fill=white,line width=.85pt] (\a,\h) circle (2pt);
 \fill[sea] (\b,\h) circle (2.2pt);
}
\end{tikzpicture}
\captionof{figure}{The optimal ratio on \(1/7<\eta\le2/5\).
An open circle excludes an endpoint and a solid dot includes it. The top step continues to \(\eta=1\).}
\label{fig:parametric}
\end{center}

A rule need only act legally on prefixes respecting the cap.
It extends to all inputs by switching to First-Fit from the current
packing at the first violation. This leaves every promised run unchanged.

\step{Above one third}
For \(\eta>1/3\), \(r=2\) and \(R_\eta=16/7\). Theorem~\ref{th:opt}
gives the upper bound. For the lower bound choose \(N\) in
Section~\ref{sec:outcomes} also large enough that \(1/3+6q\le\eta\).
This bounds every size in that construction, including the seed and
final points. All gain estimates still hold. At the endpoint \(\eta=1/3\), the optimum drops to \(29/13\).

\step{At or below one third}
Now \(r\ge3\) and \(1/(r+1)<\eta\le1/r\). Put \(\tau=1/(r+1)\).
For \(k+1\ge2\) bins at a common cut in Section~\ref{sec:ff}, the
two rejection sums give \(S\ge k-1+1/k\), as in the proof of
\cite[Claim~11]{chiy}. The cap supplies a second bound.
Every bin before the last rejected the newest mark \(w_k\) and hence has
load above \(1-1/r\). Thus each contains at least \(r\) items.

If one such bin has load at most \(1-\tau\), every item in a later
bin at the cut is larger than \(\tau\). Each later bin before the last
therefore has load above \(r\tau=1-\tau\). Pair the sole possible
exception, or any earlier bin, with the last. The pair has load above
one, giving \(S\ge1+(k-1)(1-\tau)\). Hence
\[
  \frac Sk\ge\max\left\{1-\frac1k+\frac1{k^2},\
                1-\tau+\frac{\tau}k\right\}
  \ge 1-\tau+\tau^2=\frac1{R_\eta-1}.
\]
For \(k\le r+1\) use the second term. For \(k\ge r+1\), subtracting
\(1-\tau+\tau^2\) from the first gives \((\tau-1/k)(1-\tau-1/k)\ge0\).
The two terms meet in a group of \(r+2\) bins. Summing as in
Section~\ref{sec:model} proves the bound. Appendix~\ref{app:cap}
constructs a matching adversary using blocks of \(r\) items.

\appendix
\cut{Two classes}
\section{Why two classes cannot leave all ties free}\label{app:binary}

This completes Theorem~\ref{th:classes}. Use capacity \(1000\) throughout
this appendix. For any cutoff \(P\) in these units give priority to
feasible bins containing an item of size at most \(P\). Within the
preferred feasible class take the oldest bin on an arrival of size at
most one and the newest otherwise. This is a single tie-breaking rule
for all cutoffs. The following inputs use batches at distinct successive
times. In a batch, all items arrive together in the indicated order.
An urgent item is due immediately. Every long item has a common deadline
after all point items in the block.

\subsection{Cutoff at least 249}
At one time repeat \(498,249,\underline{10}\) one hundred times.
Only the 10 in each triple is urgent. Each completed bin
has load 757 and cannot take either long item. After a new pair has been
packed, its bin is in the preferred class because of the 249. The urgent
10 goes there by the newest-bin tie-break. All 100 bins leave. Now give
75 point items of size four at distinct later times. The cost is 175.

The urgent items fill one offline bin. Fifty bins take
\(498+249+249+4\), and 25 take \(498+498+4\). This accounts for every
item, with no unused capacity. Thus \(\OPT=76\) and \(7A-16\OPT=9\).

\subsection{Cutoff below 249}
Start with 1998 batches of the following type, underlining urgent items.
\[
  \underbrace{1,\ldots,1}_{667},\
  \underline{1},\ 335,\ \underline{333},\ 335,\ \underline{333},\
  \underline{333}.
\]
All Any-Fit rules produce \(668,668,668,333\) because \(668+333>1000\).
Next give 999 batches of a second type,
\[
    320,\ 320,\ 370,\ \underline{270},\
    370,\ \underline{270},\ \underline{370},\ \underline{1}.
\]
Until the last arrival all bins are in the same class. Every 370
forces a new bin and each 270 joins the newest. The loads are now
\(640,640,640,370\). The last unit goes to the oldest bin. Every bin
in both types departs in its batch. Finally give 3965 point items of
size one at distinct later times. The cost is \(4(1998+999)+3965=15953\).

\begin{center}
\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\toprule
Dispatch & Contents before adding long units & Bins & Units per bin\\
\midrule
First type & \(1+3\cdot333\) & 1998 & 0\\
Second type & \(2\cdot270+370+1\) & 999 & 89\\
Point time & \(2\cdot335+1\) & 1998 & 329\\
Point time & \(3\cdot320+1\) & 666 & 39\\
Point time & \(2\cdot370+1\) & 999 & 259\\
Point time & \(1\) & 302 & 999\\
\bottomrule
\end{tabular*}
\captionof{table}{Offline packing for the lower cutoff. The long units
in the last column all come from the first type.}\label{tab:two}
\end{center}

Table~\ref{tab:two} uses exactly \(1998\cdot667=1332666\) long units.
All bins are full, so \(\OPT=6962\) and \(7A-16\OPT=279\).
In either case concatenate translated copies of the entire block
in disjoint time intervals. Both costs add, defeating any additive
constant. This proves the claim.

\cut{Best-Fit construction}
\section{A matching family for Best-Fit}\label{app:bf}
The ordinary lower bounds use items near \(1/2,1/3,1/6\) and perturb
them on different scales \cite{bf,johnson}. We use these size ranges
to obtain groups of one, two and five ordinary items, with a single
exceptional group of six. The dispatch problem adds two requirements.
Each group must attract its own urgent item, and all ordinary items
must still admit an efficient joint packing with point items.

\subsection{Reconciling the two groupings}
Fix an integer \(j\ge1\), put \(\eps=1/(1000\cdot10^j)\), and set
\[
 B=\tfrac12+\eps,\qquad M=\tfrac13+\eps,\qquad
 d_0=3\eps,\qquad S_i=\tfrac16-d_i .
\]
For \(i=1,\ldots,j\), write \(d=d_{i-1}\) in the definitions
\[
 \begin{aligned}
 H_i&=\tfrac16+5d+\eps, & L_i&=\tfrac13-5d-3\eps,\\
 U_i&=\tfrac13+10d+7\eps, & d_i&=10d+9\eps .
 \end{aligned}
\]
Since \(d_i+\eps=4\cdot10^i\eps\le1/250\), all sizes are positive
and \(1/7<S_i<1/6\). These are nominal sizes. In particular
\begin{equation}\label{eq:triples}
 B+M+S_0 = B+L_i+H_i = B+U_i+S_i = 1-\eps.
\end{equation}
Let \(n_i=6\cdot4^{j-i}\), including \(i=0\). Take \(n_0\) triples of
the first kind and \(n_i\) of each other kind at level \(i\).
Their total number is
\[
           T=n_0+2\sum_{i=1}^j n_i=10\cdot4^j-4 .
\]
These triples specify the future offline bins. Present the same ordinary
items grouped as in Table~\ref{tab:groups}. The four copies of \(S_{i-1}\)
per group use exactly \(4n_i=n_{i-1}\) items. Only the six copies
of \(S_j\) remain at the end.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Nominal group & Range & Copies & Load plus smallest size\\
\midrule
\(B\) & once & \(T\) & \(1+2\eps\)\\
\(M,M\) & once & \(n_0/2\) & \(1+3\eps\)\\
\(L_i,U_i\) & \(1\le i\le j\) & \(n_i\) & \(1+\eps\)\\
\(S_{i-1},S_{i-1},S_{i-1},S_{i-1},H_i\) & \(1\le i\le j\) & \(n_i\) & \(1+\eps\)\\
Six \(S_j\)'s & once & 1 & \(7S_j>1\)\\
\bottomrule
\end{tabular*}
\captionof{table}{One batch per group type and per level. The last
column excludes every ordinary item of that batch from a completed bin.}
\label{tab:groups}
\end{center}

The nominal loads in the two indexed rows are \(2/3+5d+4\eps\)
and \(5/6+d+\eps\). Each load in the table is at most \(1-\eps\),
including the last one since \(6S_j=1-6d_j\).
In particular the five-item row has both the slack needed for an
urgent item and a strict refusal margin, even at the smallest scale.

\cut{Best-Fit construction}
\subsection{Forcing one immediate dispatch per group}\label{sec:force}
Use \(F=2j+3\) distinct integer batch times \(0,\ldots,F-1\).
All ordinary items have common deadline \(F+T\). For a batch of
\(m\) copies with nominal load \(L\), put
\[
                         q=\frac{\eps}{1000m}.
\]
In copy \(i=1,\ldots,m\), increase the size of one designated ordinary
item by \(2iq\), leave the others unchanged, then immediately follow
this copy with an urgent item of size \(q\) due at the batch time.
All copies within the batch arrive at that same time in the prescribed
order. The final load of a copy is at most
\(L+2\eps/1000+\eps/1000<1\).

Every completed copy rejects all ordinary items of the next copy, by
the last column of Table~\ref{tab:groups}. Hence the ordinary items
go together in a new bin. When its urgent item arrives, the new bin
has load \(L+2iq\), whereas any earlier bin in the batch has load at most
\(L+2(i-1)q+q=L+2iq-q\). The new bin is strictly fullest and feasible.
Thus it receives the urgent item. Induction over copies and batches
now gives exactly one online bin per copy, and no bin survives its batch.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \row/\id/\shift in {2/{i-2}/0,1/{i-1}/2,0/i/4}{
 \node[anchor=east] at (2.05,\row*.82) {Copy \(\id\)};
 \draw[fill=ink!10,draw=ink] (2.3,\row*.82-.2) rectangle (5.2,\row*.82+.2);
 \node at (3.75,\row*.82) {\(L\)};
 \draw[fill=sea!25,draw=sea] (5.2,\row*.82-.2) rectangle (6.8+\shift*.81,\row*.82+.2);
}
\foreach \row/\shift in {2/0,1/2}{
 \draw[fill=rust!15,draw=rust] (6.8+\shift*.81,\row*.82-.2) rectangle
 (7.61+\shift*.81,\row*.82+.2);
 \node at (7.205+\shift*.81,\row*.82) {\(q\)};
}
\draw[slate,densely dashed] (9.23,-.43)--(9.23,1.30);
\draw[slate,densely dashed] (10.04,-.43)--(10.04,1.30);
\draw[ink,{Stealth[length=1.1mm]}-{Stealth[length=1.1mm]}] (9.23,.78)--(10.04,.78);
\node[right] at (10.16,.78) {Lead \(q\)};
\draw[rust,densely dashed] (10.04,-.2) rectangle (10.85,.2);
\node at (10.445,0) {\(q\)};
\node[right] at (10.88,0) {Arriving};
\end{tikzpicture}
\captionof{figure}{Three successive copies. The region after \(L\) is the
ordinary size increase. Previous urgent items have solid outlines.
The next one, dashed, goes to the newest bin. Only differences are to scale.}\label{fig:lead}
\end{center}

\step{Offline schedule}
All urgent items in a batch have total size \(mq=\eps/1000\) and
share one bin. Give \(T\) point items of size \(\eps/2\) at times
\(F,\ldots,F+T-1\). Assign one point item to each triple of
\eqref{eq:triples} and dispatch the triple's bin at that point. Every
ordinary window covers the chosen dispatch, and the load is at most
\[
                 1-\eps+3\cdot\frac{\eps}{500}+\frac{\eps}{2}<1 .
\]
There is a point window at each of \(F+T\) distinct times, so the
offline cost is exactly \(F+T\).

\step{Counting}
The number of medium pairs is \(n_0/2+\sum_{i=1}^j n_i=5\cdot4^j-2\).
The five-item groups and the exceptional group contribute
\(\sum_{i=1}^j n_i+1=2\cdot4^j-1\). Together with the \(T\) large
singletons and \(T\) final point items this gives
\[
             \BF=27\cdot4^j-11,\qquad
             \OPT=10\cdot4^j+2j-1 .
\]
The ordinary items contribute asymptotically \(17/10\) times \(T\)
online bins. The point items add exactly \(T\) online bins, while
offline they use the slack in the triples. The number of separate
urgent batches is only linear in \(j\). Thus the ratio tends to
\(27/10\) with unbounded optimum, proving Theorem~\ref{th:bf}.

\cut{The parametric lower bound}
\section{A matching adversary for bounded sizes}\label{app:cap}
Fix \(r\ge3\) and \(1/(r+1)<\eta\le1/r\). We prove the remaining
part of Theorem~\ref{th:parametric}. The two load estimates in
Section~\ref{sec:parametric} point to a group of \(r+2\) bins. To
produce such a group we use a tiny prefix, \(r\) blocks of \(r\) items each,
and a final item. If the algorithm opens a bin prematurely, we stop
the phase and exploit the reduced amount of stock left to pack.

\subsection{The blocks and the possible stops}
Fix \(A,p,C,m_0\) as in the theorem and increase \(C\) to zero if it
is negative. Put
\[
 \tau=\frac1{r+1},\qquad Q=r^2+r+1,\qquad c=R_\eta-1=\frac{(r+1)^2}{Q}.
\]
Choose \(\max\{p,2\}<\rho<R_\eta\) and set \(\delta=R_\eta-\rho\).
Take an integer \(M\ge\max\{m_0,Q(C+7)\}\), then an integer \(N\ge M\)
so large that the grid size \(u=\tau/N\) satisfies
\[
 u<\min\left\{\frac{\eta-\tau}{3},\frac{\tau}{3r+1},
                 \frac{\delta}{6cr^2}\right\}.
\]
Put \(H=1-u\). Use only tiny items of size \(u\) and items of sizes \(b=\tau-2u\)
and \(y=\tau+3u\). All three sizes lie in \((0,\eta]\) and are integer
multiples of \(u\), as is the unit capacity. For the target load
\(X=b+(r-1)y=1-\tau+(3r-5)u\), we have
\[
   X<1,\qquad X+b=1+(3r-7)u>1,\qquad X+y>1,\qquad ry\le H .
\]

\step{Timing and initial stock}
Use the nested gaps of Section~\ref{sec:lower}, with \(u\) here denoting
item size. The deadline bisection of Chiang et al.~\cite[Section~5,
Algorithm~2]{chiy} lets us dispatch opening items at the common time
\(t\) and keep reuse items for later phases.
Give \(M/u\) items of size \(u\) in one phase. Their volume is \(M\) and
they pack into \(M\) bins at \(t\), so the prefix optimum is \(M\).
If the rule uses \(K\ge3M\) bins, stop with \(K>\rho M+C\).
Otherwise \(M\le K<3M\) and \(Ku<3Mu\le3\tau<1\). Pack all opening items
and enough other items into one full early bin at \(t\).
The rest give tiny stock of volume \(M-1\).

\step{A further phase}
Let \(F\) be the volume of stock of size \(u\), \(n\) the number of
stock items of size \(y\), and \(W=F+ny\). Start only if
\(J=F-n\tau/r\ge2\). Give tiny items up to volume \(X\). End the
phase immediately if a second bin opens, even on the last tiny item.
Call this outcome E and write \(x\le X\) for the volume given.

Otherwise there is one bin of load \(X\), possibly departed.
Give \(r\) blocks, each consisting of \(b\) followed by \(r-1\) copies
of \(y\). Stop the phase if any \(y\) opens a bin (outcome \(\mathrm{Y}_i\)
in block \(i\)). If all blocks finish without such an opening, give one
last \(b\) and stop (outcome L). Each \(b\) must open a bin. The tiny prefix
and all completed blocks have load \(X\), so neither size fits there.
A \(y\) placed in an existing bin must join its own block's \(b\).
That bin reaches \(X\) when all \(r-1\) copies join it.
Early dispatch can only remove a reuse option.

\step{Outcomes}
Let \(A,B\) count online bins and early offline bins. Write \(D\)
for the total size of opening items in a phase and \(q=\Delta n\)
for the number of \(y\)'s that join existing bins.
\begin{center}
\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Outcome & \(\Delta A\) & \(D\) & \(q\) & \(\Delta F\)\\
\midrule
E & \(2\) & \(2u\) & \(0\) & \(x-1\)\\
\(\mathrm{Y}_i\) & \(i+2\) & \(u+ib+y\) & \(\le i(r-1)-1\)
    & \(i\tau+(3r-2-2i)u\)\\
L & \(r+2\) & \(u+(r+1)b\) & \(r(r-1)\) & \(r\tau+(r-7)u\)\\
\bottomrule
\end{tabular*}
\captionof{table}{Changes in the stock. An opening \(y\) goes into the
early bin, so it does not contribute to \(q\).}\label{tab:cap}
\end{center}

\cut{Stock for bounded sizes}
\subsection{Accounting for the remaining stock}
If the \(j\)-th \(y\) in block \(i\) opens a bin, then
\(q=(i-1)(r-1)+j-1\), with \(1\le j\le r-1\).
In \(\mathrm{Y}_i\), \(D\le u+rb+y=1+(4-2r)u\le1\), and in L,
\(D=1-(2r+1)u\). Fill one early bin with the opening items and
\((1-D)/u\) old tiny items, available since \(F\ge J\ge2\).
Send it at the phase's original \(t\), so \(\Delta B=1\).
The last column of Table~\ref{tab:cap} adds the tiny volume placed in existing bins
(\(x-2u\) or \(X-u\)) and subtracts \(1-D\). For example, in
\(\mathrm{Y}_i\) this yields \(X+ib+y-1\).
In \(\mathrm{Y}_i\), \(\Delta J=\Delta F-q\tau/r\ge(i+1)\tau/r\).
In L, \(\Delta J=\tau+(r-7)u>0\). Only E lowers \(J\), by less than one.

\step{Two potentials}
Put \(\gamma=(\rho-1)/H\), \(\alpha=r(r+1)/Q=1-1/Q\) and
\(\lambda=\gamma-\alpha\). Then \(1<\gamma\le c\) since \(\rho>2\)
and \(cu<\delta\), and \(0<\lambda\le(r+1)/Q<1\). Set
\[
  \Phi=A-\rho B-\gamma W,\qquad \Psi=\Phi+\lambda J .
\]
The coefficient \(\gamma\) charges each unit of stock for its share
of a late bin of capacity \(H\), up to rounding. The second potential
reduces the charge on tiny stock to \(\alpha\). In E,
\(\Delta W=\Delta J=x-1\). Since \(\alpha\tau=R_\eta-2\),
\[
 \Delta\Phi\ge\Delta\Psi=2-\rho+\alpha(1-x)
 \ge\delta-\alpha(3r-5)u>\delta/2 .
\]
For the other outcomes use \(i=r\) in L and put \(e=i(r-1)-q\).
As \(\Delta F\le i\tau+3ru\) and \(q\le r(r-1)\), we have
\(\Delta W=\Delta F+qy\le(ir-e)\tau+3r^2u\). Consequently
\[
\begin{aligned}
 \Delta\Psi\ge\Delta\Phi
 &\ge i+2-\rho-c\bigl((ir-e)\tau+3r^2u\bigr)\\
 &=\delta-3cr^2u+\frac{i-r+(r+1)e}{Q}.
\end{aligned}
\]
In L, \(i=r\) and \(e=0\). In \(\mathrm{Y}_i\), the opening \(y\)
ensures \(e\ge1\), so the numerator is at least \(i+1\).
Both potentials gain more than \(\delta/2\) in every further phase.

\step{Finite stopping}
After initialization \(B=1\), \(A=K\), \(W=J=M-1\), so
\(\Psi\ge M/Q+\alpha-\rho>C+4\).
While \(\Phi<C+2\), we have \(\lambda J>2\), hence \(J>2\) and
another phase is legal. The uniform gain forces a finite stop with
\(\Phi\ge C+2\). At this point \(J\ge1\), since initially \(J=M-1\)
and the last phase, if any, lowered \(J\) by less than one.

\step{Completion}
Reserve space \(u\) in each late bin. Batch the \(y\)'s in
groups of \(r\) with at most one shorter group. Each fits since \(ry\le H\).
Filling every such group to \(H\) needs tiny volume
\[
  \lceil n/r\rceil H-ny\le n(1/r-\tau)+1=n\tau/r+1\le F .
\]
All deficits lie on the grid. Pack the remaining tiny items to \(H\)
except possibly in the last bin. This uses exactly \(T=\lceil W/H\rceil\)
late bins. Give \(T\) items of size \(u\) with arrival equal to deadline
at distinct increasing times inside the final gap. All previous online
bins have left, so each point costs a fresh bin. Every stock window
covers every point. Offline, assign one point to each late bin and
dispatch there. Hence \(\OPT\le B+T\). Since \(0\le T-W/H<1\) and
\(\rho<3\),
\[
 A+T-\rho(B+T)=\Phi-(\rho-1)(T-W/H)>C .
\]
Thus \(A+T>p\,\OPT+C\), and the initial volume forces
\(\OPT\ge M\ge m_0\). Each release uses only earlier placements.
The resulting list is finite. On replay, determinism reproduces the
same actions, completing Theorem~\ref{th:parametric}.

\cut{Sources and references}
\section*{Sources and scope of verification}
\markright{Sources and references}
The ISAAC 2026 Best Paper Award Presentation inspired this work.
We draw extensively on Chiang et al.~\cite{chiy} for the Any-Fit and
First-Fit bounds, the load estimate in Claim~11, deadline bisection,
grouping of first items, four-bin batches and point windows.
The Best-Fit proof uses classical weights and size ranges \cite{bf,johnson}.

A contributor recalls that Chiang et al.\ announced the tight Best-Fit
value \(27/10\) in the talk. The program~\cite{program} documents only
the occasion. We derived our proof knowing the value and may have been
influenced by the talk. We claim neither priority nor a distinct proof.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Statement & Scope & Lean entry point\\
\midrule
Theorem~\ref{th:opt} & General lower bound and First-Fit & \texttt{OBP.sharp}\\
Theorem~\ref{th:test} & Realizable fixed comparisons & \texttt{Batch.minima\_characterization}\\
Theorem~\ref{th:micro} & Oldest-bin cutoff & \texttt{threshold}, \texttt{threshold\_absolute}\\
Theorem~\ref{th:classes} & Uniformity over ties & \texttt{minimum\_classes}\\
Theorem~\ref{th:ef} & Earliest-Fit & \texttt{exact\_EF}\\
Theorem~\ref{th:bf} & Best-Fit & \texttt{OBP.BF.exact\_BF}\\
Theorem~\ref{th:parametric} & Bounded item sizes & \texttt{OBP.Param.parametric}\\
\bottomrule
\end{tabular*}
\end{center}

Unprefixed names are relative to \texttt{OBP.EF}.
The Lean~4 entry \texttt{OBP.all\_results} collects the main ratio statements
for all seven theorems on finite lists of real data. Section~\ref{sec:model} justifies the
representation of physical dispatch by prefix assignments. The claims
concern bin counts, with no guarantee for machine arithmetic, running
time or randomized algorithms.

\step{Disclosure}
A contributor suggested deadline separation and Earliest-Fit, and relayed
the bounded-size conjecture and block construction. ChatGPT (GPT-6 Pro,
as identified by the contributor) was used for the initial stock and
Best-Fit arguments. Codex was used for the structural, Earliest-Fit
and parametric proofs, revisions, writing, formalization and AI checks.
No human proof review or peer review is claimed. LamKappa serves only
as release maintainer.

\step{Reuse}
Original text, \LaTeX{}, figures, tables and documentation are licensed
under \href{https://creativecommons.org/licenses/by/4.0/}{CC~BY~4.0}.
Original code, Lean sources and project configuration are licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache-2.0}.
We adapted the \href{https://github.com/LamKappa/research-results/tree/f945319d20729eb1b305760db42f7fb8f3b7b0bc/results/steiner-forests/paper}{steiner-forests/paper/v1 layout} under CC~BY~4.0.
Third-party terms still apply. See the README for reporting channels.

\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection

\endgroup

\end{document}